\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,graphicx,xcolor,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,array,tikz}
\definecolor{deep}{HTML}{103947}
\definecolor{sea}{HTML}{006760}
\definecolor{rust}{HTML}{A84428}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Enyan Li},
 pdftitle={Sardines on a Lattice III - Nine Ticks in the Dark}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}

\newcommand{\w}[1]{\mathtt{#1}}
\newcommand{\ph}{\varphi}
\newcommand{\N}{\mathcal N}

\newcommand{\sq}{\{-1,0,1\}^2}
\newcommand{\project}{\href{https://github.com/williamarendt/sardines-on-a-lattice}{\texttt{github.com/williamarendt/sardines-on-a-lattice}}}
\newcommand{\subhead}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\newcommand{\code}[1]{\texttt{#1}}

\definecolor{sand}{HTML}{F3EBDD}

\newcommand{\obs}{\mathcal O}

\newcommand{\front}[1]{\textcolor{rust}{\bfseries #1}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{rust}\sffamily\small\bfseries SARDINE CELLULAR AUTOMATA\quad / \quad PAPER III}\par
\vspace{7pt}
\noindent{\color{deep}\fontsize{30}{35}\selectfont\bfseries Sardines on a Lattice III\par}
\noindent{\color{deep}\Large Nine Ticks in the Dark\par}
\vspace{9pt}
\noindent{\sffamily\large\bfseries Enyan Li}\par
\nobreak\vspace{1.5pt}
\noindent{\small\sffamily East China Normal University, Shanghai\quad
\href{mailto:lienyan6@gmail.com}{lienyan6@gmail.com}}\par
\smallskip\noindent{\color{sea}\rule{\linewidth}{0.7pt}}
\begin{abstract}
Remove one cell from an otherwise occupied square lattice. At each tick an observer hears only the number of empty cells. Can the observer recover the rule? For bijections between neighbour counts and the eight compass directions, nine ticks are necessary and sufficient to identify all 5,040 classes up to square symmetry. By that deadline seven readings suffice at fixed times, six in two batches and five with sequential choices. All three bounds are sharp. With a known seed of three holes, eight ticks suffice to recover even the orientation. Exactly 73 shapes attain this bound. A much larger seed reveals the full table on the first tick. We give finite certificates for these results. When directions may repeat, 512 inequivalent rules can produce identical growing patterns forever. We describe the patterns explicitly and prove that this family is largest among rules that send counts seven and eight in different directions.
\end{abstract}
\begingroup\small
\noindent{\sffamily\bfseries\color{sea}Research process}\enspace
Enyan Li proposed the model, formulated the questions and directed the investigation. ChatGPT contributed to the mathematical analysis, proof development, programming, experiments and writing.
\par\endgroup

\section{Two schools in the dark}
The observer hears eight reports in succession,
\[
4,\quad12,\quad22,\quad37,\quad54,\quad77,\quad103,\quad132.
\]
Two rules still fit. Their first three pictures agree. By tick eight they disagree at 38 sites. At the next tick one observer hears 170 and the other hears 167.

\begin{figure}[h]
\centering
\begin{tabular}{@{}ccc@{}}
\begin{tikzpicture}[x=.244cm,y=-.244cm]\input{First}\end{tikzpicture}&\begin{tikzpicture}[x=.244cm,y=-.244cm]\input{Second}\end{tikzpicture}&\begin{tikzpicture}[x=.244cm,y=-.244cm]\input{Difference}\end{tikzpicture}\\
\small Rule 150 &\small Rule 1350 &\small Differences
\end{tabular}
\caption{The two schools at tick eight in the same coordinates. Pale cells in the first two panels are holes. On the right, rust marks the 19 holes unique to rule 150 and green the 19 unique to rule 1350.}\label{fig:opening}
\end{figure}
\noindent{\small\sffamily\color{sea}\textbf{Code and experiments}\quad\project}\par
\clearpage
\linespread{1.095}\selectfont
\subsection{The observation problem}
Paper I introduced the catalogue and classified the first response to a single vacancy \cite{I}. That first count can take only four values. We ask how much of the local rule can be read from the subsequent counts. The observer knows the positions of the initial holes and has an accurate clock. A report gives a single integer for the entire plane. No position, direction, birth or collision is reported.

The inverse problem for cellular automata has also been studied with missing sites and uncertain time stamps. For example, Bo{\l}t, Baetens and De Baets \cite{Bolt} infer one-dimensional rules from incomplete configurations with bounded time gaps. Our time stamps are known and every spatial coordinate has been discarded. The small, explicitly specified family lets us ask for the worst case and exhibit the pairs that attain it.

Three choices matter. First, how long must we wait? Second, which ticks should we listen to? Third, who chooses the initial holes? With one hole the experiment cannot reveal a compass direction. With three, a suitable placement recovers the entire oriented table a tick earlier than the one-hole experiment recovers its symmetry class.

\subsection{Rules and coordinates}
Coordinates $(r,c)$ increase south and east. Put $Q=\sq$ and $\N=Q\setminus\{0\}$. The entries of $\N$ are the ports numbered in the following order.
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Port number &1&2&3&4&5&6&7&8\\
Direction &N&NE&E&SE&S&SW&W&NW\\
\midrule
Row displacement &$-1$&$-1$&0&1&1&1&0&$-1$\\
Column displacement &0&1&1&1&0&$-1$&$-1$&$-1$\\
\bottomrule
\end{tabular}
\end{center}
A direction table $\ph:\{1,\ldots,8\}\to\N$ is used at every site and every time. Set $\ph(0)=0$. For the occupied set $S$, let $k_S(x)=|(x+\N)\cap S|$. An occupied source sends one signal. An empty site with no occupied neighbours gives birth. The synchronous update is
\begin{equation}\label{eq:update}
 F_\ph(S)=\{x+\ph(k_S(x)):x\in S\}\ \cup\
           \{x\notin S:k_S(x)=0\}.
\end{equation}
An isolated occupied source stays in place. Several signals arriving at one site merge. We start from $S_0=\Z^2\setminus P$ with $P$ finite, write $H_t=\Z^2\setminus S_t$ and set
\[
 h_t=|H_t|,\qquad \obs_T(\ph;P)=(h_1,\ldots,h_T).
\]
We omit $P$ for the single hole $\{(0,0)\}$. Except in Sections~\ref{sec:repeat} and~\ref{sec:twins}, the unknown table is a bijection unless stated otherwise.

\clearpage
\subsection{Which table is being named?}
For $g\in D_4$ let $(g\ph)(k)=g(\ph(k))$. Equation~\eqref{eq:update} commutes with simultaneous transformation of the sites and table. In particular,
\begin{equation}\label{eq:equiv}
 \obs_T(g\ph;gP+a)=\obs_T(\ph;P)\qquad(a\in\Z^2).
\end{equation}
For one hole we seek a class modulo $D_4$. The action on bijections is free, so there are $8!/8=5040$ classes. For a fixed asymmetric seed we can ask for the oriented table itself.

The \emph{inverse word} of a bijection lists the eight count labels in port order. Choose the least word in the orbit, sort these words lexicographically and rank from one, as in Paper~I. A word is canonical precisely when its first digit is the least axial digit and its second digit is smaller than its last. We shall also use \emph{forward words}, listing the port numbers for successive counts. These work for repeated directions too.
\begin{center}
\begin{tabular}{@{}rlll@{}}
\toprule
Class & Canonical inverse word & Forward word & Counts 7 and 8\\
\midrule
150 &\texttt{12453876}&\texttt{12534876}&W, SW\\
1350&\texttt{14253876}&\texttt{13524876}&W, SW\\
3240&\texttt{21876543}&\texttt{21876543}&SE, E\\
\bottomrule
\end{tabular}
\end{center}

\section{A finite calculation on an infinite plane}\label{sec:plane}
Write $v=\ph(8)$ and $K_t=H_t-tv$. For a set $K$ in this moving frame put $A=K+Q$, where $+$ denotes a Minkowski sum. Set $k(x)=8-|(x+\N)\cap K|$.

\begin{lemma}\label{lem:frame}
Starting at $K_0=P$, we have
\begin{equation}\label{eq:frame}
 K_{t+1}=A\setminus
 \{x+\ph(k(x))-v:x\in A,\ x\notin K_t\ \text{or}\ k(x)=0\},
 \qquad A=K_t+Q.
\end{equation}
Here $k$ uses $K=K_t$. In particular $K_t\subseteq P+[-t,t]^2$.
\end{lemma}
\begin{proof}
Outside $A$ every site is occupied and has count eight. Its signal returns to its own coordinates in the next moving frame. These sources cover exactly $A^c$. Inside $A$, subtract the sites filled by altered signals, stays and births. This gives~\eqref{eq:frame}. Each step enlarges the possible set by at most $Q$, which proves the inclusion.
\end{proof}

For example, writing $u=\ph(7)$, one vacancy gives $H_1=(Q+v)\setminus(\N+u)$. The report is $9-\prod_{j=1}^2(3-|u_j-v_j|)+\mathbf1_{\{u-v\in Q\}}$. Across the catalogue the values $4,6,7,8$ occur $1440,1800,1440,360$ times respectively.

\clearpage
\subsection{How far apart is far enough?}
\begin{lemma}[Separation]\label{lem:sep}
Suppose two finite seeds $P_1,P_2$ have minimum $\ell^\infty$ distance greater than $2T+2$. For $0\leq t\leq T$ their joint hole set is the disjoint union of their separate hole sets. The same assertion holds for any locally finite collection with this pairwise separation.
\end{lemma}
\begin{proof}
Use induction in the moving frame. In forming step $t$ from step $t-1$, the two sets of affected sources $A_i$ lie in $P_i+[-t,t]^2$. Their mutual distance exceeds two. Each affected source sees only its own component and its displacement in~\eqref{eq:frame} has norm at most two. Its destination cannot be in the other $A_i$. Thus both the candidate holes and the subtractions separate. This argument is local, so it applies to periodic copies as well.
\end{proof}

\begin{proposition}[Sharp torus size]\label{prop:torus}
For $T\geq 2$, a square torus of side $L\geq5$ gives the correct single-hole counts through $T$ for every bijection if and only if $L\geq 2T+3$.
\end{proposition}
\begin{proof}
Sufficiency follows by lifting a torus to its periodic copies and applying Lemma~\ref{lem:sep}. For necessity take the forward word $\w{23561784}$. Its last four directions at counts $5,6,7,8$ are N, W, NW and SE. In the moving frame the entire bottom and right edges of $[-t,t]^2$ are holes at tick $t$.

Indeed, assume the assertion at $t-1$, starting with the origin at zero. Every source on the new bottom edge is occupied and sees between one and three holes in the preceding bottom row. Its signal moves strictly up and left in this frame. No other affected source can send down to the edge, since $v=(1,1)$. The same argument applies to the right edge.

For $L\leq 2T+2$, write $L=2s+2$ or $2s+1$ with $s\leq T$. All steps before $s$ agree by separation. At step $s$ the candidate squares of different copies are still disjoint, so lifting to the periodic array can only remove holes from each square. If $L=2s+2$, the count-seven source $(s,-s)$ sends to $(s-2,-s-2)$, which wraps to $(s-2,s)$ on the right edge. For $L=2s+1$, we have $s\geq2$. The count-six source $(s,1-s)$ sends to $(s-1,-s-1)$, which wraps to $(s-1,s)$. Each arrival fills a site that is empty on the plane.
\end{proof}

Thus a $21\times21$ torus suffices for nine reports. At side 20, exactly 2,708 of the 5,040 classes give an incorrect count by tick nine. Using only the radius-two dependency bound would give side 37. We use both sizes as checks.

\begin{figure}[h]
\centering
\newcommand{\seam}[3]{%
\begin{tikzpicture}[x=.42cm,y=-.42cm]
\foreach \z in {0,#1}{
 \fill[deep!5] (\z,0) rectangle ++(7,7);
 \fill[sea!23] (\z,6) rectangle ++(7,1);
 \fill[sea!23] (\z+6,0) rectangle ++(1,7);
 \foreach \j in {0,...,7}{
   \draw[deep!27,thin] (\z+\j,0)--(\z+\j,7);
   \draw[deep!27,thin] (\z,\j)--(\z+7,\j);
 }
 \draw[deep] (\z,0) rectangle ++(7,7);
 \fill[deep] (\z+3.5,3.5) circle (1.6pt);
}
\fill[rust] (#2,6.5) circle (2.2pt);
\draw[->,rust,very thick] (#2,6.5)--(6.5,#3);
\draw[rust,thick] (6.5,#3) circle (3pt);
\end{tikzpicture}}
\begin{tabular}{@{}cc@{}}
\seam{8}{8.5}{4.5}&\seam{7}{8.5}{5.5}\\
\small $L=8$, count seven&\small $L=7$, count six
\end{tabular}
\caption{The first interference at $s=3$. Dots mark periodic copies of the initial hole. The shaded edges would be empty on the plane. In both cases a signal from the right square fills a hole in the left square. Each panel shows two candidate squares in the moving frame.}
\end{figure}

\clearpage
\section{What the ninth report settles}\label{sec:nine}
\begin{theorem}[Nine ticks]\label{th:nine}
For a single initial hole, $\obs_T$ separates the $5{,}040$ classes of bijections if and only if $T\geq 9$.
\end{theorem}
\begin{proof}
The two rules in Figure~\ref{fig:opening} give the same first eight reports. For the upper bound we use the following finite computation. Start with one block of all canonical words. For each word keep its own set $K$, initially $\{0\}$. Replace $K$ by~\eqref{eq:frame} and split each old block by the new cardinality. Never merge blocks. Induction gives exactly the partition by the observed prefix. The last row below consists entirely of singletons. Section~\ref{sec:check} gives the independent check and the input files for these computations.
\end{proof}
\begin{table}[h]\centering\small
\caption{The partition after each tick. A block of size $b$ contributes $b(b-1)/2$ unresolved pairs. The final column follows the class from Paper I.}\label{tab:prefix}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Tick & Blocks & Singletons & Largest block & Unresolved pairs & Block of 3240\\
\midrule
1&4&0&1800&3,755,880&1440\\
2&28&0&594&765,612&594\\
3&209&11&152&134,485&152\\
4&1197&344&44&21,197&17\\
5&3418&2476&15&2998&3\\
6&4719&4434&4&365&1\\
7&4998&4959&3&45&1\\
8&5034&5028&2&6&1\\
9&5040&5040&1&0&1\\
\bottomrule
\end{tabular}
\end{table}

\noindent The final six pairs appear below, with ninth reports in the same order as the rules. For 2266 and 2368 the decisive margin is just one hole.
\begin{center}\small
\begin{tabular}{@{}rrcrr@{}}
\toprule
First&Second& Common reports at ticks 1 through 8&\multicolumn{2}{c}{$h_9$}\\
\midrule
150&1350&$4,12,22,37,54,77,103,132$&170&167\\
1137&2370&$7,17,32,50,73,104,136,174$&209&215\\
2263&4888&$6,13,25,40,61,88,119,155$&196&194\\
2266&2368&$7,17,30,48,69,94,122,155$&191&190\\
2324&2423&$6,15,28,48,72,104,137,176$&220&215\\
2564&3624&$6,19,36,58,83,118,156,199$&250&253\\
\bottomrule
\end{tabular}
\end{center}
The two sequences for 2564 and 3624 agree again at tick eleven. This later agreement will matter when a report can be wrong.

\clearpage
\subsection{What a photograph would have shown}
A photograph records the set $H_t$ in coordinates relative to the initial hole. The observer either keeps the axes or identifies photographs under $D_4$. For a sequence of photographs we allow one common change of axes.

\begin{proposition}\label{pr:photo}
The photograph at tick six distinguishes all 40,320 oriented bijections. Even the first five photographs together fail to identify all classes.
\end{proposition}
\begin{proof}
For each canonical word form $H_t=K_t+tv$ and transform its ordered list of points under all eight square symmetries, sorting the result each time. Count distinct lists, their orbit minima and the minima of the histories. The census gives
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Tick &1&2&3&4&5&6\\
\midrule
Single photograph, modulo $D_4$&8&366&3129&4893&5039&5040\\
History, modulo $D_4$&8&366&3138&4896&5039&5040\\
Single photograph, axes retained&56&2928&25,032&39,144&40,312&40,320\\
\bottomrule
\end{tabular}
\end{center}
The last pair is 2647 and 3247, with inverse words $\w{21436578}$ and $\w{23416578}$. The first five frames coincide. Their reports begin $4,14,27,45,61$ and then separate at 88 and 90.
\end{proof}

\subhead{A different signal can be invisible}
The last two rules exchange the destinations for counts one and three. At the fourth update there is a count-three source at $(-1,0)$ in the old moving frame. Its two possible targets in the new frame, $(1,2)$ and $(-1,2)$, both receive other signals. Changing the route leaves the photograph unchanged. No affected source uses either changed label at the next update.

\subhead{A different photograph can sound the same}
Let $B_t$ be the number of births in the update to tick $t$, and let $L_t$ be the sum over destinations of the number of arrivals beyond the first. Counting signals on a sufficiently large torus gives $h_t-h_{t-1}=L_t-B_t$. A birth cannot coincide with an incoming signal because an arriving source would have been an occupied neighbour. The identity passes to the plane since all changes to the uniform flow are finite.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Tick &1&2&3&4&5&6&7&8&9\\
\midrule
$|H_t^{150}\mathbin{\triangle}H_t^{1350}|$ &0&0&0&2&6&14&24&38&55\\
$h_t^{150}-h_t^{1350}$ &0&0&0&0&0&0&0&0&3\\
\bottomrule
\end{tabular}
\end{center}
At tick five, rule 150 loses 19 signals to merging and gains two births. Rule 1350 loses 21 and gains four. Both observers report 17 additional holes.

\clearpage
\section{Listening on a budget}\label{sec:listen}
The clock runs through tick nine. A reading gives $h_t$ and costs one unit. In a \emph{batch} the listener commits to a set of future ticks before receiving any of their values. Successive batches may depend on everything heard so far. Times increase strictly, so the listener cannot recover a missed report. The cost of a strategy is its largest number of readings on any branch.

\begin{theorem}\label{th:budget}
The optimal costs with one, two and three batches are respectively $7,6,5$. Further batches cannot improve the last bound.
\end{theorem}

\subsection{The five ticks one must keep}
For two rules $i,j$ put $D_{ij}=\{t\leq9:h_t^i\ne h_t^j\}$. A fixed schedule succeeds precisely when it meets every $D_{ij}$. This is a test cover with integer outcomes, or equivalently a set cover of the pairs separated by each test \cite{cover}.
\begin{center}
\begin{tabular}{@{}rrclrrc@{}}
\toprule
$i$&$j$&$D_{ij}$&&$i$&$j$&$D_{ij}$\\
\midrule
858&4787&$\{5\}$&&504&3982&$\{2,3\}$\\
2705&3972&$\{6\}$&&1993&4988&$\{1,2,4\}$\\
2760&3978&$\{7\}$&&767&3112&$\{3,4\}$\\
986&3241&$\{8\}$&&&&\\
150&1350&$\{9\}$&&&&\\
\bottomrule
\end{tabular}
\end{center}

The first five pairs force every tick from five to nine. No single tick meets the three sets on the right. Exactly four choices of two earlier ticks do so,
\[
 \{1,3\},\quad\{2,3\},\quad\{2,4\},\quad\{3,4\}.
\]
Projecting the 5,040 rows onto each of the four resulting schedules gives 5,040 distinct tuples in every case. This proves the first assertion and classifies the optimal fixed schedules.

\subsection{One change of plan}
The schedule $(3,5,6,7,8,9)$ leaves only 1993 and 4988 tied. They both report 29 at tick three. In the block of 341 rules with that answer, ticks four through eight separate all rows. Thus the following two batches work.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Listen first & Answer & Then listen at\\
\midrule
3 & 29 & $4,5,6,7,8$\\
3 & any other value & $5,6,7,8,9$\\
\bottomrule
\end{tabular}
\end{center}
In particular the listener sometimes finishes before the two schools of Figure~\ref{fig:opening} have separated.

\clearpage
\subsection{Why two batches cannot do it in five}
Suppose the first batch uses $p$ readings at times $I$. It must end by tick $4+p$ if all five readings are to fit. If it ends later, even taking every remaining report uses at most four readings, a case ruled out on the next page. Short second batches can be padded. For each first answer tuple $a$, let $C(I,a)$ be its block. Call $a$ bad if no set of $5-p$ ticks after $\max I$ separates the block. Different blocks may use different sets.

For each $I$ and each possible continuation $J$, collect the first answers on rows repeated in the projection onto $I\cup J$. Intersect these answer sets over $J$. The intersection is precisely the set of bad answers. The exhaustive check gives
\begin{center}\small
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & Choices of $I$ & Minimum bad answers & All minimizing $I$\\
\midrule
1&5&3&$(1)$\\
2&15&2&$(3,5)$\\
3&35&1&$(2,4,5), (3,4,5)$\\
4&70&3&$(3,5,6,7)$\\
\bottomrule
\end{tabular}
\end{center}
Every first batch therefore has at least one answer on which the listener fails.

\subsection{The exceptional answer}
Start with $I=(3,4,5)$. Its 1,546 answers include 627 singletons. For each answer except $(24,41,62)$, take the lexicographically first separating pair among the six pairs from $\{6,7,8,9\}$. A singleton needs no more readings. The thirteen rows of the exceptional block have the following continuations.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{\qquad\qquad}rrrrr@{}}
\toprule
Rule&6&7&8&9&Rule&6&7&8&9\\
\midrule
246&88&119&152&188&3354&90&120&156&194\\
942&88&120&156&193&3401&88&\front{118}&152&188\\
1032&86&115&147&181&4004&84&111&142&183\\
1417&88&\front{118}&150&188&4042&87&116&149&190\\
1721&88&126&158&200&4076&87&117&148&187\\
1969&86&116&151&193&4856&86&122&160&204\\
2844&88&120&156&200&&&&&\\
\bottomrule
\end{tabular}
\end{center}
Read tick seven. If the answer is 118, take tick eight. Otherwise take tick nine if necessary. In particular, the two highlighted rows agree at tick nine, whereas the three rows reporting 120 agree at tick eight. The fourth report tells the listener which of the last two to keep.

\clearpage
\subsection{Nineteen rows against every four-reading listener}
Here is a lower bound that does not require trusting a search through decision trees. Restrict the adversary to the following nineteen classes. The columns are the successive reports.
\begin{center}\small
\begin{tabular}{@{}crrrrrrrrrr@{}}
\toprule
Group & Rule &1&2&3&4&5&6&7&8&9\\
\midrule
$A$&150 &4&12&22&37&54&77&103&132&170\\
&1350&4&12&22&37&54&77&103&132&167\\
&2550&4&12&22&37&55&77&103&135&170\\
&2585&4&12&22&37&54&80&105&136&170\\
&2705&4&12&22&37&53&74&101&131&164\\
&3972&4&12&22&37&53&75&101&131&164\\
\midrule
$B$&1109&4&13&29&50&74&104&140&177&226\\
&3074&6&15&29&50&75&104&136&178&226\\
&3152&6&15&29&50&75&105&138&179&220\\
&3323&7&16&29&50&75&104&132&179&220\\
&3998&4&14&29&50&77&104&138&178&213\\
&4005&7&15&29&50&75&104&136&184&225\\
&4230&6&15&29&50&74&103&138&178&220\\
\midrule
&767 &4&12&27&47&70&97&129&169&213\\
&3112&4&12&28&45&70&97&129&169&213\\
&504 &6&18&31&50&76&110&146&190&236\\
&3982&6&16&30&50&76&110&146&190&236\\
&1993&8&16&29&44&68&98&132&167&207\\
&4988&6&17&29&46&68&98&132&167&207\\
\bottomrule
\end{tabular}
\end{center}
Neither $A$ nor $B$ can be resolved by two readings from ticks five to nine. For each possible first tick in this range, take the answer below. In its block every later column has a repeated entry, and at tick nine the answer itself is repeated.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
First choice &5&6&7&8&9\\
\midrule
Answer in $A$&54&77&101&131&164\\
Answer in $B$&75&104&138&179&226\\
\bottomrule
\end{tabular}
\end{center}
If the very first reading is at or after four, rules 504 and 3982 agree through the deadline. Starting at three, answer 29. Rules 1993 and 4988 force a reading at four. Answer 50, leaving $B$ with two readings. Starting at one or two, answer 4 or 12 respectively, consistently until tick three. Rules 767 and 3112 force a reading at three or four. Answer according to $A$. Its first four columns are constant and at most two readings remain. This proves Theorem~\ref{th:budget}.\hfill$\square$

\clearpage
\section{Trading time for readings}\label{sec:delay}
Suppose the listener can afford just two readings. A fixed schedule must wait until tick 100. A live listener can finish at tick 39. Someone with a recording and permission to go backwards can finish with the first 33 ticks on tape.

\begin{theorem}\label{th:delay}
For one hole and bijective tables the following are the earliest deadlines for guaranteed identification with at most $k$ readings. The last two columns give one optimal fixed schedule and the number of such schedules at its first feasible deadline.
\end{theorem}
\begin{center}
\begin{tabular}{@{}rrrrlr@{}}
\toprule
$k$&Fixed&Live&Recording&Fixed example&Number\\
\midrule
2&\front{100}&39&33&$49,100$&1\\
3&32&15&12&$18,29,32$&2\\
4&17&10&9&$6,11,15,17$&1\\
5&12&9&9&$5,9,10,11,12$&4\\
6&10&9&9&$4,6,7,8,9,10$&4\\
7&9&9&9&$3,4,5,6,7,8,9$&4\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
For fixed times, scan deadlines $T$ upwards from nine. At the first success the schedule must contain $T$. Start with pairs tied in column $T$, choose earlier columns in decreasing order and retain only the pairs still tied at each choice. An empty list at depth $k$ gives a solution. Padding at the first feasible deadline is harmless since $T\geq k$. This visits each candidate schedule once.

For a live listener or a recording, let $C$ consist of the remaining rows, $U$ the available times and $C_{t,a}=\{i\in C:h_t^i=a\}$. Write $W(C,U,k)$ for the existence of a winning strategy. A singleton wins immediately. An unresolved block loses when no time or budget remains. In all other cases use
\begin{equation}\label{eq:dp}
 W(C,U,k)=\bigvee_{t\in U}\ \bigwedge_{a:C_{t,a}\ne\varnothing}
                  W(C_{t,a},U_t,k-1).
\end{equation}
Live listening leaves $U_t=\{u\in U:u>t\}$. A recording leaves $U_t=U\setminus\{t\}$. Induction on $k$ proves the recurrence by considering the first choice and all its answers. Evaluation on all rows with $U=\{1,\ldots,T\}$ gives the middle columns. For $k\geq5$ use Theorems~\ref{th:nine} and~\ref{th:budget}.
\end{proof}

For a concrete two-reading live strategy, listen at tick 29. Among ticks 30 through 39, take the first column with distinct entries on the surviving block. Every block has such a column. No single column through tick 100 works for all rules. Column 100 alone gives 3,629 different answers.

\clearpage
\subsection{Recognising an old friend}
Rule 3240 begins $4,13,26,45,70,103$. After five ticks it still has two companions, 3634 and 4320. The sixth report identifies it. An observer testing only this hypothesis can skip half the reports.
\begin{center}
\begin{tabular}{@{}lrrl@{}}
\toprule
Readings & Earliest deadline & Times & Values for 3240\\
\midrule
Three &6& $2,4,6$ & $13,45,103$\\
Two &11& $7,11$ & $136,341$\\
One &41& $41$ & $4711$\\
\bottomrule
\end{tabular}
\end{center}
These minima follow by testing when the projected row first becomes a singleton. At tick 42 the answer 4942 fits six rules, namely 273, 1190, 3240, 3244, 4210 and 4638. A single report can become less informative in just one step.

\subsection{What if a guess is allowed?}
Choose a class uniformly and return a single guess by tick nine. A terminal block allows one correct guess. Replace the disjunction and conjunction in~\eqref{eq:dp} by maximum and sum respectively, giving each nonempty terminal block value one. The optimal numbers of correct identifications among 5,040 trials are
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Live readings allowed &1&2&3&4&5\\
\midrule
Correct identifications &124&1521&4263&5017&5040\\
\bottomrule
\end{tabular}
\end{center}
If errors are forbidden, minimize total cost instead. Charge $|C|$ at every internal node, sum over children and minimize over $t$. Terminal costs are zero for singletons and infinite for unsolved blocks. The minimum mean is $18024/5040$ with a cap of five readings and $17949/5040$ without that cap, still by tick nine.

\subsection{What if the reports are unreliable?}
Over all pairs of distinct classes compute the minimum Hamming distance $d_H$ and the minimum maximum absolute difference $d_\infty$ between complete prefixes.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
Deadline&9&10&11&12&13&14&15&16&17&18&19\\
\midrule
$d_H$&1&2&2&3&4&4&5&6&7&8&9\\
$d_\infty$&1&1&1&1&2&2&2&2&2&2&3\\
\bottomrule
\end{tabular}
\end{center}
One known erasure needs $d_H\geq2$ and $e$ arbitrary substitutions need $d_H\geq2e+1$. Thus the first deadlines for one erasure, one substitution and two substitutions are 10, 12 and 15. If every integer report can err by one, the boxes around the rows must be disjoint, equivalently $d_\infty\geq3$. Rules 417 and 2907 admit a common noisy record through tick 18. Tick 19 suffices for every pair.

\clearpage
\subsection{Seven readings with one lie}
The full prefix first corrects a single arbitrary error at tick twelve. Must the observer now listen at every tick? We allow one of the reports actually heard to be replaced by any integer. The listener knows neither its position nor whether the error occurred.

\begin{proposition}\label{pr:noise}
With a deadline of twelve and at most one wrong answer, the optimal fixed cost is ten and the optimal live cost is seven.
\end{proposition}
\begin{proof}
For fixed times we need at least three selected differences for each pair. The $5{,}040$ rows give $2,276$ distinct sets of differing columns among the first twelve. Testing the $2^{12}$ subsets against them leaves no solution of size nine and exactly six of size ten. The six optimal schedules omit the following pairs of ticks,
\[
 \{1,2\},\quad\{1,4\},\quad\{1,5\},\quad
 \{1,8\},\quad\{2,4\},\quad\{2,8\}.
\]
For a live observer keep disjoint sets $U$ and $V$ of rows with zero and one discrepancy respectively. If tick $t$ is queried and $a$ is heard, put
\begin{equation}\label{eq:lie}
 U'=U_{t,a},\qquad V'=V_{t,a}\cup(U\setminus U_{t,a}).
\end{equation}
Every value outside the current column gives the same successor $(\varnothing,U)$. Thus it suffices to try the listed answers and one additional symbol. The listener wins as soon as $|U|+|V|\leq1$. Otherwise apply the existential choice of a future time and the universal choice of an answer in~\eqref{eq:dp}, with transition~\eqref{eq:lie}.

A useful shortcut is exact. If every tick from $t$ through twelve can be heard, the suffix works precisely when each pair has the required number of differences in the following table.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Types of the two rows &$U,U$&$U,V$&$V,V$\\
\midrule
Required differences &3&2&1\\
\bottomrule
\end{tabular}
\end{center}
Indeed the two possible Hamming balls have radii one or zero according to the remaining error allowances. If they intersect, the adversary can read from the same common suffix in response to every future query. This rules out the proposed first tick even if fewer ticks can be heard.

Starting with all rows in $U$ and none in $V$, the finite recurrence in \code{src/noise.cpp} rejects a budget of six. It accepts seven with first query at tick three. Since each transition describes exactly the possible histories, these tests prove both bounds.
\end{proof}

For comparison, with truthful answers and the same deadline, the required costs are five fixed and four live. One possible error adds five readings to the fixed cost and three to the live cost.

\clearpage
\section{Three holes recover the compass}\label{sec:three}
Now the initial holes are chosen by the observer and fixed on a labelled lattice. We ask for the full table, including its orientation. Rotating the unknown rule while keeping this seed in place can change an answer.

\begin{theorem}\label{th:three}
Three holes are necessary and sufficient to determine an oriented bijection from counts. Among three-hole seeds the earliest possible deadline is eight. Exactly 73 seeds attain this deadline up to translations and square symmetries.
\end{theorem}

\begin{proof}
A single hole is invariant under all square symmetries about its centre. Two holes $a,b$ are interchanged by $x\mapsto a+b-x$, which always preserves the lattice. In either case the half-turn of a bijection is a distinct table with the same reports forever, by~\eqref{eq:equiv}.

Fix a deadline $T$. Join two points of a triple when their $\ell^\infty$ distance is at most $R=2T+2$. If the graph is disconnected, its components have one or two points. Each component separately has the same reports under a half-turn of the rule, even though the centres of rotation may differ. Lemma~\ref{lem:sep} adds the reports up to $T$. Such a triple cannot work.

In a connected triple some vertex meets both others. Translate that vertex to the origin and take two distinct nonzero points in $[-R,R]^2$ in either order, counting their unordered pair once. For each of the eight choices of axes, sort the three points lexicographically and subtract the first point. Keep the least resulting list as a key. If there are fewer than eight distinct lists, a nonidentity symmetry followed by translation preserves the seed and defeats identification. Each remaining key occurs eight times for a path and 24 times for a triangle, according to the number of possible central vertices.

\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$T$ & $R$ & Paths & Triangles & Asymmetric keys & Successful keys\\
\midrule
7 &16&32,192&13,604&45,796&0\\
8 &18&50,949&21,591&72,540&73\\
\bottomrule
\end{tabular}
\end{center}

For every failing key the certificate gives two distinct oriented permutations with equal reports through $T$. For every successful key, sorting the $8!$ report vectors gives no adjacent equal rows. These computations use sides 80 and 48 respectively. The largest coordinate span is at most 36 in the full list and at most 11 on the successful seeds. Hence the gaps between periodic copies are at least 44 and 37, both greater than $2T+2$. This proves the claims on the plane. Failure at seven also rules out every earlier deadline.
\end{proof}

\subhead{A negative certificate by hand}
For $P=\{(0,0),(0,1),(1,2)\}$ try the inverse words $\w{54286317}$ and $\w{75463128}$. They both give $10,22,37,58,87,116,151$ before separating at 196 and 190. The first record of the seven-tick file therefore rules out this seed without inspecting the other 40,318 permutations.

\clearpage
\linespread{1.025}\selectfont
\subsection{Three of the 73 experiments}
The left seed below places two holes on one row and a third six rows below them. Their positions break every symmetry. Their individual disturbances then have to meet soon enough to reveal the direction table.
\begin{figure}[h]
\centering
\begin{tabular}{@{}ccc@{}}
\begin{tikzpicture}[x=.345cm,y=-.345cm]\input{Seed0}\end{tikzpicture} & \begin{tikzpicture}[x=.345cm,y=-.345cm]\input{Seed1}\end{tikzpicture} & \begin{tikzpicture}[x=.345cm,y=-.345cm]\input{Seed2}\end{tikzpicture}\\[3pt]
\small $P_0$ &\small $P_1$ &\small $P_2$\\[7pt]
\begin{tikzpicture}[x=.168cm,y=-.168cm]\input{Test0}\end{tikzpicture} & \begin{tikzpicture}[x=.168cm,y=-.168cm]\input{Test1}\end{tikzpicture} & \begin{tikzpicture}[x=.168cm,y=-.168cm]\input{Test2}\end{tikzpicture}
\end{tabular}
\caption{Top, three known initial holes in rust. Bottom, the holes in pale cells after eight ticks under rule 3240. Each lower panel shows the initial bounding rectangle extended by eight cells on each side in the moving frame.}\label{fig:three}
\end{figure}
\[
\begin{aligned}
 P_0&=\{(0,0),(0,6),(6,2)\},\\
 P_1&=\{(0,0),(7,4),(5,8)\},\\
 P_2&=\{(0,0),(5,10),(8,6)\}.
\end{aligned}
\]
For $P_0$ the successive numbers of distinct prefixes are
\[
 4,\quad62,\quad1036,\quad10193,\quad31204,\quad39349,\quad40262,\quad40320.
\]
There is also a particularly thin experiment. The unique successful seed of least bounding rectangle area is $\{(0,0),(0,7),(1,8)\}$, up to symmetry and translation. Its rectangle contains just 18 lattice sites.

\subhead{Which experiments save readings?}
For each success, delete one column at a time and test the resulting rows for equality. Seventeen seeds can omit tick one, one can omit tick two and 55 can omit neither. No other single deletion works and none admits both deletions separately. Hence the best fixed cost is seven. With live choices, recurrence~\eqref{eq:dp} gives five readings for two seeds, six for 47 and seven for 24. The only two that achieve five are $P_1$ and $P_2$ in Figure~\ref{fig:three}. Both can also omit the first tick in a fixed schedule.

\clearpage
\linespread{1.095}\selectfont
\subsection{Can the very first report carry the whole table?}\label{sec:first}
Theorem~\ref{th:three} minimises the number of initial holes. At the other extreme, suppose we can place as many holes as we wish and listen just once, at the very first tick. We still receive a single integer for the whole lattice.

\begin{proposition}\label{pr:first}
Let $M$ be the fewest holes in a finite seed for which $h_1$ distinguishes all 40,320 oriented bijections. Then
\[
 5{,}040\ \leq\ M\ \leq\ 287{,}972{,}739 .
\]
\end{proposition}
\begin{proof}
For $m$ initial holes let $B$ be the number of births at the first update. It depends only on the seed. As in Section~\ref{sec:nine}, $h_1\ge m-B$. Every birth fills a distinct site in $A=P+Q$ in the moving frame, so $h_1\leq |A|-B\leq9m-B$. There are at most $8m+1$ possible integer answers. This gives the lower bound.

For the upper bound take the following eleven patches. Each row of the table gives a multiplicity and nine row masks for a $9\times9$ patch. Bit $c$ of mask $r$ marks a hole at $(r,c)$, with bit zero the least significant bit. Put the copies in any order along a line with successive top left corners 13 columns apart.
\begin{center}\small
\begin{tabular}{@{}r|rrrrrrrrr@{}}
\toprule
Copies &0&1&2&3&4&5&6&7&8\\
\midrule
106,373&55&483&263&245&44&282&166&55&290\\
1,159,679&420&77&14&266&384&104&110&4&46\\
1,721,722&258&390&82&78&371&373&22&100&44\\
255,926&266&32&479&175&471&504&313&485&190\\
81,600&90&453&207&43&430&42&288&427&439\\
65,134&481&45&83&159&313&374&50&12&206\\
186,841&214&40&191&70&236&211&247&282&379\\
147,943&435&223&442&381&303&159&451&380&305\\
20,170&234&191&320&239&215&474&313&384&483\\
4,073,516&2&304&166&346&176&470&23&334&432\\
319,054&366&492&79&99&283&472&257&494&72\\
\bottomrule
\end{tabular}
\end{center}
The minimum separation is at least five, so Lemma~\ref{lem:sep} applies at $T=1$. For each permutation compute $h_1$ for the eleven patches separately and take their scalar product with the first column. Sorting gives 40,320 distinct integers with minimum 435,785,082 and maximum 579,614,316. Summing the numbers of marked bits with the same weights gives the stated number of holes.
\end{proof}

This construction trades an enormous amount of space for time. With one prescribed hole we do not know whether any single report can identify the class.

\clearpage
\section{When directions repeat}\label{sec:repeat}
We now allow any direction table. All direction tables from here on are written as \emph{forward} words. Write $q=|\operatorname{im}\ph|$ for the number of ports used by counts one through eight. The seed is again a single hole.

There are $(8^8+4\cdot2^8)/8=2{,}097{,}280$ classes. Indeed the identity fixes every table, each reflection fixes two ports and the nonidentity rotations fix none. If $\ph(7)=\ph(8)$ the one hole simply travels with the flow forever. Conversely the first report is one only in this case. Call the remaining 1,835,072 classes \emph{nondegenerate}. The excluded count follows from the same orbit calculation with seven free entries.

\begin{theorem}\label{th:repeated}
Twelve reports suffice to recognise every bijection and identify its class among all direction tables. Eleven do not. Among nondegenerate tables with $q\geq7$, the exact deadline for identification of every class is 18.
\end{theorem}
\begin{proof}
Generate the $8^8$ forward words, keeping the lexicographic minimum of each orbit. Sort the nondegenerate representatives by their report vectors and group equal prefixes. In the first row below we count bijections whose block contains a nonbijection. In the second we restrict to the 141,120 nondegenerate classes with $q\geq7$ and count distinct prefixes.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Tick &7&8&9&10&11&12\\
\midrule
Bijections still in doubt &3275&1069&141&13&1&0\\
Blocks for $q\geq7$ &120,147&137,815&140,711&141,059&141,114&141,119\\
\bottomrule
\end{tabular}
\end{center}
Together with Theorem~\ref{th:nine} the zero proves the first upper bound. The last bijection in doubt is rule 1549. Reflecting its standard forward word $\w{15623478}$ about the vertical axis gives $\w{15487632}$. This representative and the nonbijection $\w{15323478}$ both give
\[
 4,\ 13,\ 27,\ 45,\ 68,\ 96,\ 128,\ 167,\ 209,\ 259,\ 311.
\]
Their twelfth reports are 374 and 369 respectively.

The second row stays at 141,119 through tick 17 and reaches 141,120 at tick 18. Representatives $\w{15267634}$ and $\w{15867634}$ give identical photographs through tick 17. At tick 18 their reports are 446 and 447. Their agreement cannot be explained by a change of axes, since the common first and third ports N and NE fix the axes.
\end{proof}

Rule 3240 illustrates the effect of the prior assumption. Its first six reports place it among 31 classes in the larger catalogue. Its seventh identifies it uniquely. In the original catalogue the sixth already sufficed.

\clearpage
\subsection{A family of 512 rules with the same entire movie}
\begin{theorem}\label{th:ladder}
Among nondegenerate classes the largest number with identical reports for all time is 512. There is a unique family of this size. Even their absolute photographs agree in suitable orientations. With the additional restriction $q\geq6$ the maximum is 60.
\end{theorem}

\begin{figure}[h]
\centering
\begin{tabular}{@{}ccc@{}}
\begin{tikzpicture}[x=.222cm,y=-.222cm]\input{Ladder0}\end{tikzpicture}&\begin{tikzpicture}[x=.222cm,y=-.222cm]\input{Ladder1}\end{tikzpicture}&\begin{tikzpicture}[x=.222cm,y=-.222cm]\input{Ladder2}\end{tikzpicture}\\
\small $t=3$&\small $t=6$&\small $t=9$
\end{tabular}
\caption{All 512 tables give this pattern. The panels show the possible square in the frame moving northeast. The proof uses a frame moving east.}\label{fig:ladder}
\end{figure}
\begin{proof}
Fix $\ph(8)=\mathrm{NE}$, $\ph(7)=\mathrm{SE}$ and $\ph(2)=\ph(5)=\ph(6)=\mathrm E$. The remaining entries $1,3,4$ are arbitrary. No square symmetry except the identity fixes both specified diagonals, so the $8^3$ choices are inequivalent.

Use coordinates $(y,x)=(r,c-t)$. For $t\geq1$ the holes are
\[
 \bigcup_{m=1}^t\bigl(\{-2m\}\times[-m,m]\ \cup\
             \{1-2m\}\times\{-m,m\}\bigr)\ \cup\ \{(-1,0)\},
\]
with integer intervals understood. The first step gives two rows of three. To check the induction let $A$ be the holes thickened by $Q$. Each row of $A$ is a centred interval. From top to bottom its radii are $t+1$ on rows $-2t-1,-2t$, then $m+1$ on $1-2m$ for $1\le m\le t$ and $m+2$ on $-2m$ for $0\le m<t$.

Every hole has an occupied neighbour. Counting holes in three adjacent rows gives only $2,5,6,7$ occupied neighbours at occupied sites of $A$. Count seven occurs exactly at $(-2t-1,\pm(t+1))$ and $(-2m,\pm(m+2))$ for $0\le m<t$. These sources move down one row. All other occupied sources in $A$ stay. Outside $A$ the flow moves up one row. Thus no old hole is filled. The lower count-seven sites are refilled from below and the top two remain vacant. Outside $A$ the only new holes are the row of width $2t+3$ just above it, by the nested intervals. This proves the formula and gives $h_t=t^2+4t+1$.

Exactly $5\cdot4\cdot3=60$ choices use six ports. In the full nondegenerate census the unique largest block at tick six has size 512. Restricting to $q\geq6$, the largest block at tick seven has size 60. Further reports can only split blocks.
\end{proof}
\clearpage
\section{A signal hidden in plain sight}\label{sec:twins}
The 512 tables differ at labels the experiment never uses. Can a signal actually take two different routes without changing a single frame? This happens even when one table uses seven directions.

\begin{theorem}\label{th:twins}
For each pair in the following table the two absolute hole sets coincide for every $t\geq0$. The two tables differ at count four, which an occupied source uses in the second update. Within each pair one table uses six ports and the other seven.
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Pair & Forward words & Directions at four & Common flow\\
\midrule
I & $\w{11278643},\ \w{11288643}$ & W, NW & E\\
II & $\w{11522467},\ \w{11532467}$ & NE, E & W\\
\bottomrule
\end{tabular}
\end{center}
For pair I, $h_t=2t^2+7t-6$ for $t\geq13$. For pair II,
\[
 4h_t=9t^2+(17+(t\bmod 2))t-b_{t\bmod4},\qquad
 (b_0,b_1,b_2,b_3)=(8,11,6,11),\quad t\geq4.
\]
\end{theorem}

\begin{figure}[h]
\centering
\begin{tabular}{@{}cc@{}}
\begin{tikzpicture}[x=.133cm,y=-.133cm]\input{Twin0}\end{tikzpicture}&\begin{tikzpicture}[x=.133cm,y=-.133cm]\input{Twin1}\end{tikzpicture}\\
\small Pair I, 1,314 holes&\small Pair II, 1,396 holes
\end{tabular}
\caption{One photograph per pair at tick 24. Inside each $49\times49$ square, pale sites are holes. The straight edges, diagonal interfaces and repeated interior motifs suggest which distances and residues to record.}\label{fig:twins}
\end{figure}

At the second update, in both experiments the origin of the old moving frame is occupied with four occupied neighbours. The common pictures survive that change of direction. The two experiments themselves even begin with the same eight reports, $4,14,30,51,76,105,139,176$, then separate at 218 and 220.

To prove equality for arbitrarily large times we give a finite test for the patterns in Figure~\ref{fig:twins}. It checks every site, including the occupied background between holes.

\clearpage
\subsection{Why checking finitely many squares suffices}
\begin{proof}[Proof of equality in Theorem~\ref{th:twins}]
Index $K_t$ by adding $(t,t)$, so the new indices satisfy $0\leq r,c\leq2t$. Outside this square the hole bit is zero. Inside it, record a key consisting of the residues of $r,c,t$ modulo $p$ and the following six integers clipped to $[-C,C]$,
\begin{equation}\label{eq:key}
 r,\quad c,\quad 2t-r,\quad 2t-c,\quad r-c,\quad r+c-2t .
\end{equation}
Compute both movies by~\eqref{eq:frame} through $T=3(C+5+p-1)$. At each site check that the two bits agree and that every occurrence of the key has the same bit. These tests give the following finite dictionaries.
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Pair & $C$ & $p$ & $T$ & Distinct keys\\
\midrule
I&11&2&51&5265\\
II&7&4&45&3927\\
\bottomrule
\end{tabular}
\end{center}
To extend a dictionary, reflect indices in the midlines of the square and exchange axes to write a site in the sector $0\leq a\leq b\leq t$. Remember the transformation, without assuming that the pattern has any of these symmetries. Put
\[
 i=a,\qquad j=b-a,\qquad k=t-b,\qquad i+j+k=t.
\]
Up to signs and order the six forms are $i,i+j,i+2j+2k,i+j+2k,j,j+2k$. When $t>T$, one of $i,j,k$ is at least $C+5+p$. Reduce that variable by $p$ and undo the transformation at size $t-p$. Residues agree. Each form is unchanged or has the same sign and magnitude at least $C+5$ at both sites. Thus the output key is unchanged.

The update of this bit reads only sites at time $t-1$ of the form
\[
 (r,c)-(1,1)+v+d,\qquad \|d\|_\infty\leq2.
\]
Indeed we must inspect a possible source and its neighbours. Since $v$ is horizontal of length one, each form in~\eqref{eq:key} changes by at most five from output to input, including the change of time. The change for a given offset is the same in both squares. Therefore corresponding inputs have identical keys or are both outside. By strong induction the dictionary gives their actual bits. Applying either update now gives the bit already tested at the smaller output site. This proves that the same dictionary gives both movies and establishes equality of both movies for all time. Their common $v$ gives equality also in the original coordinates.
\end{proof}

\clearpage
\subsection{Counting the sites certified by a key}
\begin{proof}[Proof of the count formulas in Theorem~\ref{th:twins}]
Split the square into the eight sectors used above, assigning boundaries in a fixed order. Membership on a shared boundary depends only on which sector coordinates vanish. Within a sector, split each of $i,j,k$ into individual values below $C$ and progressions of step $p$ beginning at $C,\ldots,C+p-1$. Each product of three such sets has a constant key. Indeed every form with a large variable present is already clipped, and the residues are fixed.

The contribution of a product to $\sum_{t\geq0}h_tz^t$ is either zero or a product of three factors. A singleton contributes $z^a$ and a progression contributes $z^a/(1-z^p)$. With common denominator $(1-z^p)^3$ the numerator has degree at most $3(C+p-1)$. Thus
\[
 h_t-3h_{t-p}+3h_{t-2p}-h_{t-3p}=0\qquad(t>3(C+p-1)).
\]
The displayed formulas in Theorem~\ref{th:twins} satisfy the same recurrence whenever all four terms are in their stated range. Direct checks from their starting ticks through $T$ include the three preceding values for each residue needed to continue beyond $T$. This proves both claims.
\end{proof}

\section{Reproducing the finite checks}\label{sec:check}
The computational material for this paper is in \code{papers/03/} at the project address on page one. Run the following commands at the repository root with Python 3.10 or later. Leave assertions enabled.
\begin{quote}\small\ttfamily
python papers/03/reproduce.py\\
python papers/03/reproduce.py --full\\
python papers/03/figures.py
\end{quote}
The first command requires only the standard library. It checks the catalogue order, recomputes all nine counts, compares photographs, tests the batch arguments and builds the two dictionaries. The second adds the exhaustive checks with a C++17 compiler. Use \code{--full --serial} if OpenMP is unavailable. The third regenerates the fourteen lattice panels from the rules. Open \code{dark.html} offline to replay the six final pairs or test a listening strategy.

\subhead{Two ways to count}
One implementation stores a growing square of hole bits in the moving frame. A second stores occupied rows of a fixed torus as bit sets. It adds eight neighbour bits in parallel, shifts each count mask in its assigned direction and takes the union with the zero-neighbour mask. The two calculations agree through tick 100 on all 5,040 canonical rows using side 203. At nine ticks we also check all 40,320 orientations on side 37.

\clearpage
\subhead{What the certificates establish}
The first field of each row in \code{data/counts.txt} is a canonical inverse word. The next 100 fields are $h_1,\ldots,h_{100}$. Both \code{src/listen.cpp} and \code{src/noise.cpp} read only this table. Thus an independent calculation of the schedules does not require an implementation of the dynamics.

For the triples, \code{shapes.py} constructs the quotient independently and deletes one key per record of \code{data/triples7.txt} or \code{data/triples8.txt}. A missing or repeated key fails the check. For each negative record \code{src/triples.cpp} runs only the two named rules. For a positive record it runs every oriented permutation. The large seed in Section~\ref{sec:first} takes just eleven small updates per permutation.

For general tables, \code{src/catalogue.cpp} checks each retained representative on the plane and a torus through tick 14, extending to 18 for $q\geq7$. The output records largest block sizes as well as the number of blocks. These are finite upper bounds on permanent ambiguity. Only the constructions in Sections~\ref{sec:repeat} and~\ref{sec:twins} establish the corresponding infinite agreements.

\section{Open problems}\label{sec:open}
Unless the question varies the seed or the rule family, start with a single hole and a bijection. The distinction between identifying a class and recovering its orientation matters most in the first two questions.
\subhead{1. Can one hole ever speak in a single number?}
Does any $t$ make $\ph\mapsto h_t$ injective on the 5,040 classes? The pair $(49,100)$ works jointly and no individual time up to 100 works. Rule 3240 is already alone at tick 41 and shares its answer with five others one tick later. A failure at a long list of times would still leave the question open.

A stronger positive result would give a time after which \emph{every} single report suffices. Its negation is equivalent, by finiteness, to some fixed pair agreeing at infinitely many ticks. Do any two bijective classes meet infinitely often in this way? Even for the six pairs on page~\pageref{tab:prefix} the question concerns the long term behaviour of two growing patterns.

\subhead{2. How many holes buy a tick?}
Let $m(T)$ be the minimum number of holes that identify all oriented bijections from the first $T$ reports. We have $m(T)=3$ for $T\geq8$, $m(7)\geq4$ and $m(1)=M$ from Proposition~\ref{pr:first}. Is $m(7)=4$? The gap between the bounds for $m(1)$ is particularly wide. Can one encode all directions with fewer than a million holes? Which bounds survive if the seed has to be connected by steps in $\N$?

\clearpage
\subhead{3. What forces the last six pairs to separate?}
The census tells us exactly when the final tie disappears. Can a geometric property of the growing boundary explain why every change of a bijective table must become audible by tick nine? One intermediate target is to classify how distinct photographs can maintain equal net losses $L_t-B_t$ for several updates after their first difference. The two rules in Figure~\ref{fig:opening} do this for five consecutive updates.

\subhead{4. How much information can merging destroy forever?}
Let $B(T)$ count the different single-hole prefixes among all nondegenerate direction tables. Since the family is finite, $B(T)$ eventually stabilizes. What are its limiting value and the first time it reaches that value? At tick 14 there are 1,830,350 blocks, while Theorem~\ref{th:ladder} alone gives an upper bound of $1{,}834{,}561$ for the limit. Consecutive equal block counts are insufficient to certify stabilization, as the seven-port census shows.

Does equality of all reports imply equality of all photographs after a single common change of axes? Theorem~\ref{th:twins} shows why tracing the first use of a changed direction does not settle this question. A pair with identical counts forever but geometrically different photographs would separate these two notions of observation.

\subhead{5. What is the cheapest reliable schedule?}
With one possible substitution, the costs at tick 12 are ten fixed and seven live. Determine the first feasible deadlines for smaller budgets in the two models. How many rounds of adaptation are needed to attain seven at tick 12? For a different error model, suppose every report is accurate to within one. How many readings are needed by tick 19?

\subhead{6. What happens in a larger neighbourhood?}
In dimension $d$ with all $3^d-1$ nonzero neighbours of the unit cube, the moving frame proof gives a necessary condition for identification from one hole,
\[
 \prod_{t=1}^T (2t+1)^d\ \geq\ \frac{(3^d-1)!}{2^d d!}.
\]
Indeed $1\le h_t\le(2t+1)^d$ since a finite nonempty set of holes has a boundary hole that cannot give birth. The signed coordinate permutations act freely on bijections. For $d=3$ this forces $T\geq9$. Is there even a finite deadline that works?

\end{document}